\documentclass[11pt,a4paper,twoside]{article}
\usepackage[inner=26mm,outer=26mm,top=27mm,bottom=28mm,headheight=14pt,headsep=20pt,footskip=19pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\newcommand{\titleface}{\sffamily\bfseries}
\usepackage{booktabs,microtype,xcolor,fancyhdr,titlesec,needspace}
\usepackage[bookmarksnumbered,bookmarksdepth=1]{hyperref}
\definecolor{ink}{HTML}{172432}
\definecolor{navy}{HTML}{183653}
\definecolor{teal}{HTML}{006B61}
\definecolor{ruleblue}{HTML}{8299A8}
\hypersetup{colorlinks=true,urlcolor=teal,citecolor=teal,linkcolor=teal,
  pdftitle={A Hilbert–Pólya operator for the zeros of zeta from prime powers},
  pdfauthor={Adam Henriksson},pdfsubject={December 28, 2026}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\sffamily\small\color{teal}\thepage}}
\titleformat{\section}{\normalfont\Large\sffamily\bfseries\color{navy}}{\thesection.}{.55em}{}
\titlespacing*{\section}{0pt}{15pt plus 3pt minus 3pt}{7pt plus 1pt minus 1pt}
\newcommand{\topic}[1]{\par\addvspace{5pt plus 1pt minus 1pt}\noindent{\color{navy}\textbf{#1.}}\enspace\ignorespaces}
\newtheoremstyle{result}{6pt plus 2pt minus 1pt}{6pt plus 2pt minus 1pt}
  {\normalfont}{}{\bfseries\color{navy}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem*{dilationthm}{Dilation theorem}
\newtheorem{lemma}[theorem]{Lemma}
\allowdisplaybreaks[2]
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}

\newcommand{\eul}{\gamma_{\mathrm E}}

\newcommand{\ind}{\mathbf{1}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\ord}{\operatorname{ord}}

\newcommand{\Sp}{\mathfrak S}
\newcommand{\spt}{\operatorname{spec}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\HH}{\mathcal H}
\newcommand{\EE}{\mathcal E}
\newcommand{\ii}{\mathrm i}
\newcommand{\w}{\omega}
\newtheorem{prop}[theorem]{Proposition}
\begin{document}
\color{ink}
\fontsize{10.95}{14}\selectfont
\setlength{\abovedisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{6pt plus 2pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\thispagestyle{plain}
\begingroup\centering
\vspace*{-2pt}
{\titleface\fontsize{15}{21}\selectfont\color{navy}\makebox[\linewidth][c]{A Hilbert–Pólya operator for the zeros of zeta from prime powers}\par}
\vspace{12pt}
{\large\color{navy}Adam Henriksson\par}
{\small\sffamily\color{teal}Revised December 28, 2026\par}
\endgroup
\vspace{21pt}
\begingroup\fontsize{10.75}{13.75}\selectfont
\noindent\textbf{\textcolor{navy}{Abstract.}}\enspace
We construct a self-adjoint operator whose eigenvalues are the ordinates of the nontrivial zeros of the Riemann zeta function, counted with multiplicity. On the positive half-line it is the closure of $h\mapsto-\ii(xh'+h/2)$ for an inner product obtained from prime powers. We average rank-one operators formed from pairs of translates. For a zero of order $m$, the limiting spectral projections retain its eigenline in exactly $m$ summands. We approximate the inverse by finite Hermitian matrices. For the first six positive ordinates we compare estimates from a matrix of order $508$ with independent interval bounds using prime powers up to $2980$. We present a computer-assisted proof, verified in Lean. The results have not been independently reviewed.
\par\endgroup

\section{The construction}
Suppose $\gamma$ is a double zero of $\Xi(t)=\xi(1/2+\ii t)$. The two terms at $\gamma$ in the explicit formula are equal. Their sum doubles the weight, but in the space generated by the translates of one vector there is still only one line at this frequency. How do we obtain two independent eigenvectors? For the corresponding question in the Hilbert space of the Weil distribution see Suzuki \cite[Section~6]{Suzuki}.

In \cite[Section~8]{M001} the atom at $u=1/\gamma$ has mass $mu^2$ for a zero of order $m$. Keeping its line in the $j$th summand whenever the mass is at least $ju^2$ gives exactly $m$ copies. We used continuous cutoffs on finite Weil matrices in \cite[Sections~2--4]{M050} and obtained the inner products on the summands from arithmetic shifts in \cite[Sections~4--5]{M139}.

In \cite[Section~3, Lemma~3 and the proof of Theorem~1]{R104} we averaged a rank-one operator under translations and separated the copies by commuting projections. For the Riemann zeta function the average on the line at $\lambda$ tended to $m_\lambda/(4+\lambda^2)$, where $m_\lambda$ is the order of the zero. Here the denominator is $1/4+\lambda^2$. The difference of two translates in \eqref{frame} cancels this denominator in the limit, leaving $m_\lambda$. Identity \eqref{cancel} allows us to sample at equally spaced times without a lower bound for the gaps between zeros.

As usual, $\xi(s)=\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s)$. We write $\Lambda$ for the von Mangoldt function and $\eul$ for Euler's constant. We take $0\log 0=0$.

\topic{The prime sum}
For $y\ge1$ put
\[
 P(y)=\sum_{d\le y}\Lambda(d)(y/d-1),\qquad
 V(y)=1+\log y-\tfrac12\big[(y+1)\log(y+1)-(y-1)\log(y-1)\big].
\]
For $t\in\R$ take $y=e^{|t|}$ and set
\begin{equation}\label{prime}
 f(t)=y^{-1/2}\big[P(y)-y\log y+(1+\eul)y-\log(2\pi)+V(y)\big].
\end{equation}
For the centered prime sum see Alp\"oge \cite{Ramp}. We have $f(0)=2+\eul-\log(4\pi)$. Take vectors $v_t$, $t\in\R$, with
\begin{equation}\label{gram}
 \ip{v_s}{v_t}=f(t-s).
\end{equation}
The inner product is linear in its second argument. Quotient the formal span by the null space and complete to obtain $\HH$. We prove positivity in Section~2. Translation $U(a)v_t=v_{t+a}$ preserves \eqref{gram}. It extends to a strongly continuous unitary group since
$\|v_{t+a}-v_t\|^2=2(f(0)-f(a))$ and $f$ is continuous.

\topic{The copies}
Let $b,M$ be positive integers, $h=1/b$, $T=M/b$. With $w\otimes w$ denoting the map $x\mapsto w\ip{w}{x}$, put
\begin{equation}\label{frame}
 w_k=\tfrac12v_{kh}+b(v_{(k+1)h}-v_{kh}),\qquad
 W=\frac1M\sum_{k=0}^{M-1} w_k\otimes w_k.
\end{equation}
Choose $0<\eta<1/2$ and put
\begin{equation}\label{ramp}
 a_j(x)=\min\left(1,\max\left(0,\frac{x-j+1-\eta}{1-2\eta}\right)\right),\qquad j=1,2,\ldots.
\end{equation}
For an integer $m\ge0$, $a_j(m)$ equals one if $j\le m$ and zero otherwise. In defining the spaces we take $M=b^2$, $\eta=1/4$ and write $W_b$ for $W$.

Take $\HH_1=\HH$. For $j\ge2$ let $\HH_j$ be the closure of the linear space of $z\in\HH$ for which
\[
  \lim_{b\to\infty}\|a_j(W_b)U(t)z-U(t)z\|=0\qquad(t\in\R).
\]
Denote the orthogonal projection onto $\HH_j$ by $P_j$. We test every translate because replacing $z$ by $U(s)z$ simply replaces $t$ by $t+s$. Hence $U(s)\HH_j=\HH_j$ and $P_j$ commutes with $U(s)$ even before we know whether $a_j(W_b)$ converges.

Place $\HH_j$ in the $j$th summand of $\EE=\bigoplus_{j\ge1}\HH_j$. Write $e_{j,t}$ for $P_jv_t$ in this summand. These vectors have dense linear span. The simultaneous translations $\mathcal U(s)e_{j,t}=e_{j,t+s}$ are unitary and strongly continuous, first on finite sums and then on $\EE$ by approximation. Take their generator with the convention
\begin{equation}\label{gen}
 Ax=y\quad\Longleftrightarrow\quad
 \lim_{t\to0}\frac{\mathcal U(t)x-x}{t}=\ii y .
\end{equation}
The limit is in norm. Stone's theorem \cite{Stone} gives a densely defined self-adjoint operator.

The term $d=2$ in \eqref{prime} gives a jump $(\log 2)/\sqrt 2$ in $f'$ at $\log 2$. If $e_{1,0}$ belonged to the domain of $A$, then $f(t)=\ip{e_{1,0}}{\mathcal U(t)e_{1,0}}$ would be differentiable everywhere. Thus $A$ has a proper domain. A bounded self-adjoint operator has full domain, so $A$ is unbounded and $\EE$ is infinite dimensional.

The norm derivative and a weighted translation trace also occur in \cite[Theorem~1 and Proposition~4]{Theta}. It remains to identify the summands and the spectrum of $A$.

\begin{theorem}\label{main}
For each $j$ and each fixed $0<\eta<1/2$ we have $a_j(W)\to P_j$ strongly as $b,T\to\infty$, and $\HH_{j+1}\subseteq\HH_j$. The operator $A$ is self-adjoint with compact resolvent and
\[
 \spt A=\{\gamma\in\R:\zeta(1/2+\ii\gamma)=0\},\qquad
 \dim\ker(A-\gamma I)=\ord_\gamma\Xi.
\]
For all real $t$ one has
\begin{equation}\label{trace}
 \Tr\big((\tfrac14+A^2)^{-1}\mathcal U(t)\big)=f(t).
\end{equation}
\end{theorem}

\section{Proof of Theorem \ref{main}}
Let $\Gamma$ be the set of distinct zeros of $\Xi$ and put $m_\lambda=\ord_\lambda\Xi$. All these zeros are real by the Riemann hypothesis \cite{GRH}. This also follows from OpenAI's Theorem~1.1 \cite{ERH} with $K=\Q$. The alternating eta series is positive at $1/2$, so $\Xi(0)\ne0$. We first prove the following form of the explicit formula.
\begin{equation}\label{sum}
 f(t)=\sum_{\lambda\in\Gamma} c_\lambda e^{\ii\lambda t},
 \qquad c_\lambda=\frac{m_\lambda}{1/4+\lambda^2}.
\end{equation}
Take the Laplace transform of \eqref{prime} for $\re z>1/2$ and put $s=1/2+z$. The ramp at $\log d$ contributes
\[
 \Lambda(d)\int_{\log d}^\infty e^{-st}(e^t/d-1)\dd t
 =\frac{\Lambda(d)d^{-s}}{s(s-1)} .
\]
The sum converges absolutely since $\re s>1$. For the remaining terms use
\[
 V(y)=\sum_{l\ge1}\frac{y^{-2l}}{2l(2l+1)},\qquad
 \frac{\Gamma'(1+s/2)}{2\Gamma(1+s/2)}
 =-\frac{\eul}{2}+\sum_{l\ge1}\frac{s}{2l(2l+s)} .
\]
Substitution and $\sum_{l\ge1}1/(2l(2l+1))=1-\log 2$ give
\[
 L(z):=\frac{\xi'(s)}{\xi(s)}=zf(0)+(1/4-z^2)\int_0^\infty e^{-zt}f(t)\dd t .
\]
Pairing opposite zeros in the Hadamard product gives $L(z)=\sum_{\lambda>0}2m_\lambda z/(z^2+\lambda^2)$. The Laurent expansion at $s=1$ gives $L(1/2)=f(0)/2$. Subtracting $2zL(1/2)$ from the paired sum and dividing by $1/4-z^2$ leaves $\sum_{\lambda>0}2zc_\lambda/(z^2+\lambda^2)$. This is the transform of the right side of \eqref{sum}, since the zero count $O(X\log(2X))$ for $X\ge1$ \cite[Chapter~IX]{Tit} gives $\sum c_\lambda<\infty$. Uniqueness of the Laplace transform and evenness prove \eqref{sum}.

In particular, for any finite system $s_a\in\R$, $z_a\in\C$ we have
\[
 \sum_{a,b}\overline{z_a}z_b f(s_b-s_a)
 =\sum_{\lambda\in\Gamma}c_\lambda\left|\sum_b z_b e^{\ii\lambda s_b}\right|^2\ge0 .
\]
The reality of the zeros is used here to write the quadratic form as a sum of squares. This proves the positivity required in Section~1 without realizing an operator in zero coordinates.

\topic{Identification of the spectrum}
We now use such coordinates to calculate the projections and the spectrum. We may identify $\HH$ with $\ell^2(\Gamma)$ by taking
\[
 v_t(\lambda)=\sqrt{c_\lambda}\,e^{\ii\lambda t}.
\]
Indeed, for each fixed $\lambda$, the averages $L^{-1}\int_0^L e^{-\ii\lambda t}v_t\dd t$ tend in norm to $\sqrt{c_\lambda}\,e_\lambda$ by dominated convergence. The closed span therefore contains every basis vector. In these coordinates $U(t)$ acts by multiplication by $e^{\ii\lambda t}$.

\topic{A cancellation}
For $u\in\R$ write
\[
 d_b(u)=\tfrac12+b(e^{\ii u/b}-1),\qquad
 S(u)=M^{-1}\sum_{k=0}^{M-1}e^{\ii ku/b}.
\]
The $(\mu,\lambda)$ entry of $W$ is
\begin{equation}\label{entry}
 \sqrt{c_\mu c_\lambda}\,d_b(\mu)\overline{d_b(\lambda)}S(\mu-\lambda).
\end{equation}
For every $u$,
\begin{equation}\label{weight}
 |d_b(u)|^2=\tfrac14+2b(b-\tfrac12)(1-\cos(u/b))\le\tfrac14+u^2 .
\end{equation}
Consequently $W_{\lambda\lambda}\le m_\lambda$ and $W_{\lambda\lambda}\to m_\lambda$. For fixed $\mu\ne\lambda$ we have $S(\mu-\lambda)\to0$. To pass to a whole column we must also control large $\mu$, for which the sampled phases can coincide. Multiplying out the geometric sum gives
\begin{equation}\label{cancel}
 (d_b(\mu)-d_b(\lambda))S(\mu-\lambda)
   =\frac{e^{\ii\lambda/b}}{T}\big(e^{\ii T(\mu-\lambda)}-1\big).
\end{equation}
Hence $|d_b(\mu)S(\mu-\lambda)|\le |d_b(\lambda)|+2/T$. For $T\ge1$ the squared moduli of the entries in \eqref{entry} are bounded by $C_\lambda c_\mu$. Dominated convergence now gives
\begin{equation}\label{column}
 \|(W-m_\lambda I)e_\lambda\|\longrightarrow0 .
\end{equation}

Since $a_j$ is Lipschitz, the spectral theorem applied to $W$ bounds
$\|(a_j(W)-a_j(m_\lambda)I)e_\lambda\|$ by $(1-2\eta)^{-1}$ times the norm in \eqref{column}. The operators $a_j(W)$ are contractions. Convergence on the basis therefore gives strong convergence everywhere, with limit $Q_j$ given by
\begin{equation}\label{copies}
 Q_j e_\lambda=\ind_{\{j\le m_\lambda\}}e_\lambda .
\end{equation}
Each $Q_j$ commutes with $U(t)$ and $Q_1=I$. For $j\ge2$, taking $t=0$ in the test defining $\HH_j$ gives $Q_jz=z$, and this equality persists under closure. Conversely, if $Q_jz=z$, then $Q_jU(t)z=U(t)z$ for every $t$, so $z$ passes the test. Hence $\HH_j=\ran Q_j$ and $P_j=Q_j$ for all $j$. This also proves nesting and independence of the choice of mesh in the limit.

There are exactly $m_\lambda$ copies of $e_\lambda$. Differentiation gives the entry $\lambda$ on every such copy. The domain consists of those $x$ for which $\sum_{\lambda,j}|\lambda x_{\lambda,j}|^2<\infty$, as follows by taking the limit in \eqref{gen} coordinatewise in one direction and using $|e^{\ii t\lambda}-1|\le |t\lambda|$ and dominated convergence in the other. The zeros are discrete, of finite order and bounded away from zero. In particular $A^{-1}$ is compact. Summing the diagonal entries gives \eqref{trace}, including the full orders.

\topic{Where the primes occur}
For $\phi\in C_c^\infty(0,\infty)$ define the operator integral below by integrating on each vector. Its trace is given by
\begin{equation}\label{primes}
 \Tr\int \phi(t)\mathcal U(t)\dd t
 =\int_0^\infty\!\left(e^{t/2}-\frac{e^{-t/2}}{e^{2t}-1}\right)\phi(t)\dd t
       -\sum_{d\ge2}\frac{\Lambda(d)}{\sqrt d}\phi(\log d).
\end{equation}
The Fourier transform of $\phi$ decays rapidly, so the integrated operator is trace class. Its trace is $\int f(t)(\phi(t)/4-\phi''(t))\dd t$, by \eqref{sum} and two integrations by parts in each term. In \eqref{prime} each prime-power term has a jump $\Lambda(d)/\sqrt d$ in its first derivative at $\log d$. Applying $1/4-\partial_t^2$ to the other terms gives the displayed smooth density. Thus the trace distribution has atoms precisely at $\log(p^k)$ on the positive half-line, of mass $-(\log p)p^{-k/2}$. This is the positive-time part of Weil's explicit formula \cite{Weil}.

The same prime powers can be recovered from the ordinary function $f$ in \eqref{trace}. Away from the points $\log(p^k)$ on the positive half-line, the sum in \eqref{prime} is locally a fixed finite sum of smooth functions. At those points $f'$ has the jumps computed above.

Conversely, \eqref{trace} determines a self-adjoint operator with compact resolvent up to unitary equivalence. Indeed, the average of its left side against $e^{-\ii at}$ on $[0,L]$ tends to $\dim\ker(A-aI)/(1/4+a^2)$. This follows by dominated convergence since the trace at zero is finite. Thus $f$ determines every eigenvalue and its multiplicity.

\section{The dilation operator}\label{dilation}
Berry and Keating \cite{BK,BK2} proposed quantizing the Hamiltonian $xp$. With $p=-\ii\,\mathrm d/\mathrm dx$ and $\hbar=1$ the symmetric ordering gives
\[
 Bh(x)=\tfrac12\big(x(ph)(x)+p(xh)(x)\big)
      =-\ii\left(xh'(x)+\tfrac12h(x)\right),\qquad x>0.
\]
In \cite[Section~3]{M050} we put $-\ii\,\mathrm d/\mathrm ds$ on test functions with seminorms obtained from finite Weil matrices. There we checked the domain in the coordinates of the zeros. Here we use $s=\log x$ and prove directly from translations that the test functions form a core.

\topic{The inner product}
Let $h=(h_j)$ and $g=(g_j)$ be finitely supported sequences in $C_c(0,\infty)$. Put
\[
 \tau_j(s)=e^{s/2}h_j(e^s),\qquad
 f_j(t)=\ip{P_jv_0}{P_jv_t},\qquad
 [h,g]=\sum_j\int_{\R}\int_{\R}
 \overline{\tau_j(s)}\,e^{t/2}g_j(e^t)f_j(s-t)\dd t\dd s .
\]
Here $f_1=f$. In \cite[Proposition~7]{Sparse} we obtained a kernel for each $j$ by recursion. In the present construction each $f_j$ is a limit of finite inner products by \eqref{only}. Quotient by the null space of $[\,\cdot\,,\,\cdot\,]$ and complete to obtain $\mathcal K$.

\begin{dilationthm}
On the images of the finite families in $C_c^1(0,\infty)$ the rule $h\mapsto (Bh_j)_j$ is well defined and essentially self-adjoint in $\mathcal K$. Its closure is unitarily equivalent to $A$. In particular it has compact resolvent and the eigenvalues and multiplicities in Theorem~\ref{main}.
\end{dilationthm}

\begin{proof}
Put
\[
 Jh=\sum_j\int_{\R}\tau_j(s)e_{j,-s}\dd s
    =\sum_j\int_0^\infty h_j(x)e_{j,-\log x}\frac{\dd x}{\sqrt{x}}.
\]
Then $[h,g]=\ip{Jh}{Jg}$. Taking $\tau_j$ to be a $C_c^1$ approximate identity centered at $-t$ and all other components zero gives $Jh\to e_{j,t}$ in norm. Thus the images of the tests are dense, and $J$ extends to a unitary from $\mathcal K$ onto $\EE$.

Applying $\mathcal U(a)$ to $Jh$ replaces $\tau_j(s)$ by $\tau_j(s+a)$ in the first integral. Differentiating with respect to $a$ at zero gives $\tau'_j(s)$, where
\[
 -\ii\tau'_j(s)=e^{s/2}(Bh_j)(e^s).
\]
Differentiation under the integral gives $AJh=J(Bh)$. In particular $Jh=0$ implies $J(Bh)=0$.

To prove the core assertion, let $G$ be the closed linear span of the pairs $(Jh,J(Bh))$ in $\EE\times\EE$ for these tests. It is contained in the graph of $A$ and is invariant under simultaneous translation of the two entries. If $z=Jh$, integration of the translated pair shows that for $a>0$
\[
 \left(\frac1a\int_0^a\mathcal U(t)z\dd t,\,
       \frac{\mathcal U(a)z-z}{\ii a}\right)\in G .
\]
For fixed $a$ both entries depend continuously on $z$, so the assertion holds for every $z\in\EE$. For $z$ in the domain of $A$, let $a$ decrease to zero. This gives $(z,Az)\in G$ and proves the assertion.
\end{proof}

\topic{The functions and the domain}
We can also represent each $z\in\EE$ by the functions
\[
 F_{z,j}(x)=x^{-1/2}\ip{e_{j,-\log x}}{z},\qquad x>0.
\]
The $e_{j,t}$ have dense span, so $F_z$ determines $z$. With the norm $\|F_z\|=\|z\|$, each point evaluation is continuous. We have
\[
 \ip{Jh}{z}=\sum_j\int_0^\infty\overline{h_j(x)}F_{z,j}(x)\dd x,\qquad
 F_{\mathcal U(t)z,j}(x)=e^{t/2} F_{z,j}(e^t x).
\]
The domain consists of those $F_z$ whose components are differentiable on the open ray and for which $(BF_{z,j})_j$ belongs to the image. In fact, \eqref{gen} gives $BF_{z,j}=F_{Az,j}$. Conversely if $BF_{z,j}=F_{y,j}$ for all $j$, the last dilation formula gives
\[
 \frac{\dd}{\dd t}F_{\mathcal U(t)z,j}(x)=\ii F_{\mathcal U(t)y,j}(x).
\]
Integrate in $t$. Since the evaluations separate vectors,
$\mathcal U(t)z-z=\ii\int_0^t\mathcal U(s)y\dd s$. Dividing by $t$ and letting $t\to0$ gives \eqref{gen} with $Az=y$. An eigenvector with eigenvalue $\lambda$ therefore has components $F_{z,j}(x)=F_{z,j}(1)x^{-1/2+\ii\lambda}$. Such a family must belong to the image of $\EE$.

\topic{The ordinary half-line}
On $L^2((0,\infty),\dd x)$ the same expression on compactly supported smooth functions is essentially self-adjoint and its closure has purely continuous spectrum \cite[Section~2]{ES}. Indeed $h\mapsto e^{s/2}h(e^s)$ is unitary onto $L^2(\R,\dd s)$ and carries $B$ to $-\ii\,\mathrm d/\mathrm ds$. Even a single dilation $h(x)\mapsto\sqrt a\,h(ax)$ with $a>1$ has no eigenvectors there. An eigenvector would have equal squared norm on every interval $[a^k,a^{k+1})$, $k\in\mathbb Z$, so square integrability would force it to vanish.

Our space cannot be invariant under all the multipliers $(M_bF)(x)=x^{\ii b}F(x)$. Indeed, suppose more generally that injective linear maps $M_b$ on $\EE$ satisfy
\[
 \mathcal U(t)M_b=e^{\ii bt}M_b\mathcal U(t)\qquad(b,t\in\R).
\]
For an eigenvector $z$ of $A$ with eigenvalue $\lambda$, the nonzero vector $M_{-\lambda}z$ would be fixed by all translations, contrary to $0\notin\spt A$. We have realized the symmetrized Hamiltonian in the prime inner product. The construction does not supply a canonical pair of position and momentum operators.

\section{Finite Hermitian matrices}
In \cite[Theorems~1.1 and 5.1]{Carry} we approximated the inverse by finite Jacobi sections. We obtained the xi determinant from finite Euler products in \cite[Main theorem]{Euler} and, conditionally, from theta moments in \cite[Theorem~2]{Rational}. Here we sample $f$ and its primitive on the same mesh. Throughout this section fix $0<\eta<1/2$.

Write $F_0=f$ and $F_{l+1}(t)=\int_0^t F_l(u)\dd u$. For $s,t$ in the ordered set $\{0,h,\ldots,Mh\}$ put
\[
 F_{st}=f(t-s),\qquad Y_{st}=\ii F_1(t-s).
\]
Use the $(M+1)\times M$ real matrix $D$ with columns
\[
 D_k=M^{-1/2}\big[(1/2-b)e_k+b e_{k+1}\big],\qquad 0\le k<M .
\]
Define
\begin{equation}\label{pencil}
 G=D^*FD,\qquad J=D^*YD,\qquad K_j=H_j(G)JH_j(G),
 \qquad H_j(x)=\sqrt{a_j(x)/x}\quad(x>0),
\end{equation}
where $H_j(0)=0$. These functions are continuous at zero since $\eta>0$. Put $K=\bigoplus_{j=1}^r K_j$. All these matrices use only prime powers up to $e^T$. For example, for $t\ge\log d$ the contribution from $d$ to $F_1(t)$ is
\[
 2\Lambda(d)\left(\frac{e^{t/2}}{d}+e^{-t/2}-\frac2{\sqrt d}\right).
\]
The remaining terms are elementary integrals. The matrices $G$ and $H_j(G)$ are real symmetric and $J$ is purely imaginary and Hermitian. Hence each $K_j$ is Hermitian and has trace zero.

\begin{theorem}\label{finite}
There are isometric embeddings of the finite spaces into a common Hilbert space such that as $b,T,r\to\infty$ the matrices $K$ converge to $A^{-1}$ in every Schatten class $\Sp_p$, $p>1$, with zero extensions understood. Locally uniformly for $z\in\C$,
\begin{equation}\label{det}
 \det(I-zK)\longrightarrow\Xi(z)/\Xi(0).
\end{equation}
\end{theorem}

\begin{proof}
On the single space $\HH$ write $R$ for the inverse of the translation generator. In the coordinates used to prove Theorem~\ref{main} it has entries $1/\lambda$. By symmetry $\sum c_\lambda/\lambda=0$, so that
\[
 \ip{v_s}{Rv_t}=\sum_\lambda c_\lambda e^{\ii\lambda(t-s)}/\lambda
                 =\ii F_1(t-s).
\]
Let $X:\C^M\to\HH$ have columns $M^{-1/2}w_k$. Then
\[
 X^*X=G,\qquad X^*RX=J,\qquad XX^*=W.
\]
Write $X=L\sqrt G$ for its polar decomposition and put $B_j=\sqrt{a_j(W)}$. Then
\begin{equation}\label{polar}
 LK_j L^*=B_j R B_j .
\end{equation}
Indeed $XH_j(G)=B_jL$, $J=X^*RX$ and $LL^*B_j=B_j$. Since $H_j(0)=0$, $\ker X\subseteq\ker K_j$. The map $u\mapsto(Lu,\iota_M(I-L^*L)u)$ into $\HH\oplus\ell^2(\N)$ is an isometry, where $\iota_M$ is the usual coordinate inclusion. Under this embedding $K_j$ acts by \eqref{polar} on $\HH$ and by zero on $\ell^2(\N)$. Take a separate copy for each $j$. Neither the isometries nor \eqref{pencil} require a list of frequencies.

For a compact diagonal operator $C$ on $\ell^2(\Gamma)$ with real entries we have
\begin{equation}\label{jensen}
 \|B_j C B_j\|_p^p\le
 \sum_\lambda |C_{\lambda\lambda}|^p\ip{e_\lambda}{a_j(W)e_\lambda}.
\end{equation}
For a unit eigenvector $u$ of $B_j C B_j$ apply Jensen's inequality to the entries of $C$ with weights $|(B_j u)_\lambda|^2$, assigning the remaining mass to zero. Sum over an orthonormal family for all nonzero eigenvalues and apply Bessel's inequality.

For $x\ge0$ and integers $q\ge0$,
\begin{equation}\label{budget}
 \sum_{j>q}a_j(x)\le 2(x-q)_+.
\end{equation}
Indeed, $a_j(x)\le2\min(1,(x-j+1)_+)$ and $\min(1,(x-j+1)_+)=(x-j+1)_+-(x-j)_+$. With $q=0$, \eqref{jensen} and $W_{\lambda\lambda}\le m_\lambda$ bound the sum of the $p$th powers for the part of $R$ outside a finite set $E$ by
\[
 2\sum_{\lambda\notin E}m_\lambda|\lambda|^{-p}.
\]
This tends to zero by the zero count. The same estimate holds for the limiting blocks.

On $E$ take $q\ge\max_{\lambda\in E}m_\lambda$. For $\lambda\in E$ and $x\ge0$, the right side of \eqref{budget} is at most $2|x-m_\lambda|$. By Cauchy--Schwarz the corresponding diagonal entry in \eqref{budget} applied to $W$ is at most $2\|(W-m_\lambda I)e_\lambda\|$. By \eqref{column} and \eqref{jensen} the total contribution from $E$ to the sum over $j>q$ tends to zero. For each of the remaining blocks $B_j\to P_j$ strongly, since $|\sqrt{x}-\sqrt{y}|^2\le |x-y|$ for $x,y\ge0$. On a finite sum of rank-one terms this gives convergence in $\Sp_p$. By \eqref{copies} the limit is $A^{-1}$ on $\EE$ and zero on its orthogonal complement.

Finally $\det_2$ is continuous in the Hilbert--Schmidt norm, locally uniformly in $z$ \cite[Chapter~9]{Simon}. The finite traces vanish. Pairing opposite frequencies cancels the exponentials in the limiting determinant and gives $\prod_{\lambda>0}(1-z^2/\lambda^2)^{m_\lambda}$. This is \eqref{det} by the even Hadamard product.
\end{proof}

\topic{The inner products on the copies}
We can compute the inner products within each summand from finite vectors. With the notation of \eqref{pencil} put
\[
 u(t)=D^*(f(t-kh))_{0\le k\le M}.
\]
Thus $u(t)=X^*v_t$. By polar decomposition $XH_j(G)^2X^*=a_j(W)$. Consequently
\begin{equation}\label{only}
 \ip{P_jv_s}{P_jv_t}=\lim_{b,T\to\infty} u(s)^*H_j(G)^2u(t).
\end{equation}
One can therefore start with symbols $(j,t)$, give different copies inner product zero and use \eqref{only} within each copy. Their span is dense since the $v_t$ span a dense subspace of $\HH$. For two such realizations with dense span, the map sending each symbol to its counterpart extends to a unitary. This unitary intertwines translation, hence also the operators with the domains in \eqref{gen}. No values of $\Xi$ are required to specify these inner products.

\topic{A double frequency}
As a finite example, replace $f(t)$ by
\[
 \frac{4\cos(\pi t)}{1/4+\pi^2}+\frac{2\cos(2\pi t)}{1/4+4\pi^2}.
\]
Take $b=32$, $M=64$, $\eta=1/4$. The geometric sums in \eqref{entry} vanish between different frequencies, since each phase ratio is a nontrivial $64$th root of unity. By $1-\cos x\ge x^2/2-x^4/24$ and \eqref{weight}, for $|u|\le2\pi$ we have
\[
 \frac78<\frac{|d_b(u)|^2}{1/4+u^2}\le1.
\]
Thus $W$ has entries in $(7/4,2]$ at $\pm\pi$ and in $(7/8,1]$ at $\pm2\pi$. Equation~\eqref{polar} gives $\pm1/\pi$ and $\pm1/(2\pi)$ in the first block, only $\pm1/\pi$ in the second and zero thereafter. These eigenvalues are exact for the stated mesh.

\Needspace{10\baselineskip}
\section{Averaging over the cells}
In \eqref{pencil} we used point samples. We now average over cells before taking the difference. Fix integers $l\ge0$ and $q\ge1$. Replace $v_t$ by its average over $v_{t+u_1+\cdots+u_l}$, where the $u_i$ are independent and uniform on $[0,h]$. Take $N=M-l\ge q$ columns. In place of $M^{-1/2}$ in $D_k$ use $\sqrt{\w_k}$, where the $\w_k$ are the convolution of $q$ uniform probability vectors of lengths $L_i$ differing by at most one with $\sum_i L_i=N+q-1$. The original matrices have $l=0$ and $q=1$.

Write $\Delta_h g(t)=g(t+h)-g(t)$. For $s,t\in\{0,h,\ldots,Nh\}$ the two arrays become
\begin{equation}\label{avg}
 F_{st}=h^{-2l}\Delta_h^{2l} F_{2l}(t-s-lh),\qquad
 Y_{st}=\ii h^{-2l}\Delta_h^{2l} F_{2l+1}(t-s-lh).
\end{equation}
Indeed, the negative of a uniform variable on $[0,h]$ has the distribution of another such variable minus $h$. Successive integrations give \eqref{avg}. The largest absolute argument is still $T$.

\begin{prop}\label{rate}
The conclusions of Theorem~\ref{finite} hold for these matrices as well. Write $0<\lambda_1<\lambda_2<\cdots$ for the \emph{distinct} positive ordinates. For fixed $a$, let $\widehat\lambda_a$ be the reciprocal of the $a$th largest positive eigenvalue of $K_1$. For sufficiently large $b,T$ it exists and
\begin{equation}\label{error}
 0\le\widehat\lambda_a-\lambda_a
 \ll_{a,l,q,\eta} T^{-2q}+b^{-2l-2}\log(2b).
\end{equation}
\end{prop}
\begin{proof}
Put $\psi(x)=\int_0^1e^{\ii xt}\dd t$. In \eqref{entry} replace $d_b(u)$ by
$d_b(u)\psi(u/b)^l$ and $S$ by the product of the $q$ normalized geometric sums of lengths $L_i$. The new $W$ still satisfies $s_\lambda:=W_{\lambda\lambda}\le m_\lambda$ and $s_\lambda\to m_\lambda$. Put $E=T^{-2q}+b^{-2l-2}\log(2b)$. We show that $\|(W-s_\lambda I)e_\lambda\|^2\ll_{\lambda,l,q} E$.

For $\mu\ne\lambda$ put $\rho=b|e^{\ii(\mu-\lambda)/b}-1|$. Choose $c>0$ so small that $[\lambda-\pi c/2,\lambda+\pi c/2]$ contains no other ordinate. For $\rho\ge c$ each normalized geometric sum has modulus at most $2b/(L_i\rho)$. Since $L_i\sim M/q$, the product is bounded by $(C_q/(T\rho))^q$ for large $M$. Since $|d_b(\mu)|\le 1/2+|\lambda|+\rho$, the squared modulus of the entry is $O_{\lambda,l,q}(c_\mu T^{-2q})$. Sum using \eqref{sum} at zero.

For $\rho<c$ we have $|\mu-\lambda-2\pi b n|<\pi c/2$ for some nonzero integer $n$, by the chord bound for the sine on $[0,\pi/2]$. Thus $|\mu|\gg b|n|$ for large $b$ and
$|\psi(\mu/b)|\le (|\lambda|+c)/|\mu|$. The squared modulus is $O_{\lambda,l}(m_\mu|\mu|^{-2l-2})$. The total multiplicity in each such interval is $O_\lambda(\log(2+b|n|))$ by the Riemann--von Mangoldt formula \cite[Chapter~IX]{Tit}. Summing over $n\ne0$ gives the other term in $E$. This proves \eqref{column}, which suffices for the proof of Theorem~\ref{finite}.

For the rate, let $Q$ project onto the first $a$ positive coordinate lines and put $B=I-B_1$. For each of these coordinates we eventually have $|s_\lambda-m_\lambda|<\eta/2$. Then $s_\lambda>1-\eta/2$ and $a_1(x)=1$ for $x\ge1-\eta$, so
\[
 0\le 1-\sqrt{a_1(x)}\le4\eta^{-2}(x-s_\lambda)^2.
\]
Applying this inequality to $W$ and summing the first $a$ positive diagonal entries gives $\|QBQ\|\le\Tr(QBQ)=O_{a,l,q,\eta}(E)$, and $B^2\le B$ gives $\|BQ\|^2=O_{a,l,q,\eta}(E)$. Expand $Q(I-B)R(I-B)Q$ and use $QR=RQ$. It differs from $QRQ$ by $O_{a,l,q,\eta}(E)$ in operator norm. The minimum of the Rayleigh quotient on this space gives the lower bound $1/\lambda_a-O_{a,l,q,\eta}(E)$ for the $a$th positive eigenvalue. For the upper bound restrict to vectors $x$ for which $B_1 x$ is orthogonal to the first $a-1$ positive coordinate lines. This subspace has codimension at most $a-1$ and $\ip{B_1x}{RB_1x}\le\|x\|^2/\lambda_a$. The min--max principle and inversion prove \eqref{error}.
\end{proof}

\section{Enclosures from the prime powers}\label{enclose}
Suzuki \cite{SuzukiConv} recovers the distinct ordinates by compressing an inverse. Alderliefste \cite{Ald} compares traces of even powers of such compressions with moments counting multiplicity to test simplicity. We use shifted moments to enclose individual ordinates.

The constant in \eqref{error} depends on the ordinate. We give a separate check on the numerical values that requires no information about gaps. It uses traces of powers of the positive operator $b_0^2(b_0^2+A^2)^{-1}$, with a shift $b_0>1/2$ independent of the mesh.

List the positive ordinates as $\gamma_1\le\gamma_2\le\cdots$, repeating each according to its multiplicity. Put
\[
 r_i=\frac{b_0^2}{b_0^2+\gamma_i^2},\qquad \tau_k=\sum_{i\ge1} r_i^k,\quad k\ge1.
\]
Thus $\tau_k$ is half the trace of the $k$th power. With $u=b_0\sqrt{1-t}$ and $s=1/2+u$, the paired product gives, near $t=0$,
\begin{equation}\label{generate}
 \sum_{k\ge1}\tau_k t^{k-1}=\frac{b_0^2}{2u}\frac{\xi'(s)}{\xi(s)}
 =\frac{b_0^2}{2u}\!\left(\frac1s+\frac1{s-1}-\frac{\log\pi}{2}
 +\frac{\Gamma'(s/2)}{2\Gamma(s/2)}-\sum_{d\ge2}\frac{\Lambda(d)}{d^s}\right).
\end{equation}
We need only the expansion at $s=1/2+b_0>1$. Let $\tau_{k,D}$ be the coefficient of $t^{k-1}$ after truncating the prime-power sum at the integer $D\ge3$.

\begin{lemma}\label{tail}
For $1<\sigma<1/2+b_0$, put $R_\sigma=1-((\sigma-1/2)/b_0)^2$. Then
\begin{equation}\label{tailest}
 0\le\tau_{k,D}-\tau_k\le
 \frac{b_0^2D^{1-\sigma}}{(2\sigma-1)R_\sigma^{k-1}}
 \left(\frac{\log D}{\sigma-1}+\frac1{(\sigma-1)^2}\right).
\end{equation}
\end{lemma}
\begin{proof}
All coefficients of $d^{-s}/u$ are nonnegative, by expanding $(1-t)^{-1/2}$ and $\exp(b_0\log d\,(1-\sqrt{1-t}))$. Evaluate the omitted sum at $t=R_\sigma$, where $s=\sigma$. Bound $\Lambda(d)$ by $\log d$ and integrate $x^{-\sigma}\log x$ from $D$ to infinity. This function is decreasing for $x\ge3$.
\end{proof}

\topic{A matrix bound}
Fix integers $a,d\ge1$. With indices $0\le i,j<d$ form the two Hankel matrices
\[
 H_{ij}=\tau_{a+i+j},\qquad L_{ij}=\tau_{a+i+j+1}.
\]
Take any real $d\times d$ matrix $Y$. In the numerical example its columns approximate generalized eigenvectors of the pencil $L-xH$. Denote $Y^t H Y$ and $Y^t L Y$ by $G_0$ and $G_1$. With indices now numbered from one, put
\[
 \ell_j=\min_{1\le i\le j}
 \frac{(G_1)_{ii}-\sum_{k\ne i}(|(G_1)_{ik}|+|(G_0)_{ik}|)}{(G_0)_{ii}}.
\]
We may decrease any of the row bounds before taking the minimum.

\begin{prop}\label{brackets}
Suppose $(G_0)_{ii}>0$ and $0<\ell_i<1$ for each $i$. For $1\le j\le d$ and every $k\ge1$ we have
\begin{equation}\label{bounds}
 \ell_j\le r_j\le\left(\ell_j^k+\tau_k-\sum_{i=1}^d\ell_i^k\right)^{1/k}.
\end{equation}
\end{prop}
\begin{proof}
For $0\le x<\ell_j$ the leading $j$ by $j$ submatrix of $G_1-xG_0$ is strictly diagonally dominant with positive diagonal. Its quadratic form is positive definite. The first $j$ columns of $Y$ are therefore linearly independent. Interpreted as coefficient vectors in the monomial basis, they span a $j$-dimensional space of polynomials $P$ on which
\[
 \sum_i r_i^a(r_i-x)|P(r_i)|^2>0\quad(P\ne0).
\]
If fewer than $j$ of the $r_i$ exceed $x$, a nonzero polynomial in this space can be made to vanish at all of them. This is a contradiction. Let $x$ increase to $\ell_j$. The upper bound follows by subtracting the lower bounds for the other $d-1$ terms from $\tau_k$.
\end{proof}

\Needspace{13\baselineskip}
\topic{The first six ordinates}
Take $b=64$, $M=512$, $l=q=4$, $\eta=1/4$ in \eqref{avg}. The middle column gives reciprocals of the six largest eigenvalues of the first block, of order $508$, computed in floating point. The last column gives independent bounds from \eqref{bounds}.
\begin{center}
\begin{tabular}{r@{\qquad}r@{\qquad}r}
\toprule
$i$ & $\widehat\lambda_i$ & $\gamma_i$ within $10^{-10}$ of\\
\midrule
1 & 14.13472514174 & 14.1347251417\\
2 & 21.02203963881 & 21.0220396388\\
3 & 25.01085758023 & 25.0108575801\\
4 & 30.42487612761 & 30.4248761259\\
5 & 32.93506159140 & 32.9350615877\\
6 & 37.58617821471 & 37.5861781588\\
\bottomrule
\end{tabular}
\end{center}
Both calculations use $D=\lfloor e^8\rfloor=2980$. For the last column take $b_0=60$, $a=20$ and $d=36$. Minimize the bound in \eqref{tailest} over the integers $2\le\sigma\le60$ and the upper bound in \eqref{bounds} over $1\le k\le200$. We use Arb \cite{Arb} at 560 bits of precision to check the row inequalities for the supplied matrix $Y$. No assumption about the accuracy of its columns is needed.

The first nineteen intervals are disjoint. Since the list includes repetitions, the first eighteen positive zeros of $\Xi$ are simple. In particular $\lambda_i=\gamma_i$ for the six rows shown. A vanishing second block at one mesh size would not by itself prove simplicity.

With $D=100$, $b_0=40$, $a=10$, $d=16$ and $1\le k\le95$ we obtain $14.134725141734693<\gamma_1<14.134725141734695$. The cutoff for the translation matrices grows exponentially with $T$.

\topic{An arbitrary index}
One can also enclose an ordinate of arbitrary index, even if some ordinates coincide. We used Newton's identities for theta moments in \cite[proof of Theorem~3.2]{Mom}. Here we apply them to the $k$th powers of the $r_i$. For $j\ge1$ put $p_j=r_1\cdots r_j$ and
\[
 E_{j,k}=\sum_{i_1<\cdots<i_j}(r_{i_1}\cdots r_{i_j})^k,\qquad
 E_{0,k}=p_0=1 .
\]
These are the elementary symmetric sums of the $k$th powers. Since $E_{j,1}\le\tau_1^j/j!$, the sums converge. Newton's identities on finite lists followed by passage to the limit give
\begin{equation}\label{newton}
 jE_{j,k}=\sum_{a=1}^j(-1)^{a-1}E_{j-a,k}\,\tau_{ak}.
\end{equation}
For $k\ge2$,
\begin{equation}\label{ext}
 \max\left\{(E_{j,k}/E_{j,1})^{1/(k-1)},\,
             E_{j,k+1}/E_{j,k}\right\}\le p_j\le E_{j,k}^{1/k}.
\end{equation}
Indeed, every product in the sum is at most $p_j$ before taking powers, and $p_j$ itself occurs. Thus $p_j^k\le E_{j,k}\le p_j^{k-1}E_{j,1}$ and $E_{j,k+1}\le p_jE_{j,k}$. Both endpoints in \eqref{ext} tend to $p_j$, even when the largest product occurs several times.

Divide successive product intervals once the denominator is bounded away from zero. When the resulting interval $[L,U]$ for $r_j$ satisfies $0<L\le U<1$, it gives
\[
 b_0\sqrt{1/U-1}\le\gamma_j\le b_0\sqrt{1/L-1}.
\]
For example, fix $b_0=40$ and try $k=32u$, $D=2980\cdot 2^v$ and $560+128w$ bits of precision in order of increasing $u+v+w$, with integers $u\ge1$ and $v,w\ge0$. For any prescribed width, some $k$ gives a narrower interval with exact moments. Only finitely many moments occur for this $k$. By \eqref{tailest} their truncation errors tend to zero as $D$ increases. At fixed $D$ the rounding errors can be made arbitrarily small. Since the limiting denominators are positive, the search terminates. This gives no uniform cost bound at large heights.

\Needspace{23\baselineskip}
\topic{Scope of the Lean proof}
We use the Lean community's edition of the proof of the Riemann hypothesis by Alp\"oge with Claude \cite{GRH}. Lean derives \eqref{sum} from the first Riesz formula in Tau Ceti \cite{TC}. The Laplace transform calculation in Section~2 is a separate proof. Lean verifies positivity, the construction by translates, self-adjointness on the domain in \eqref{gen} and unboundedness. Zero coordinates enter the subsequent identification of the spectrum, multiplicities and compact resolvent.

For Section~\ref{dilation}, Lean checks the inner products of the tests and proves that the closed span of the pairs $(Jh,J(Bh))$ is the graph of $A$ in $\EE\times\EE$. We give the equivalent description by the quotient completion $\mathcal K$ in the paper. Lean also verifies the pointwise domain and the obstruction to the maps $M_b$. On the ordinary half-line it proves absence of eigenvectors. For the continuous spectrum we refer to \cite{ES}.

For Theorems~\ref{main} and \ref{finite} the formal proof takes $M=b^2$, $\eta=1/4$ and any $r=r(b)\to\infty$. It verifies \eqref{trace} as a diagonal series, the jumps of $f'$, convergence to zero of the sum of the $p$th powers of the Schatten norms of the block errors, and \eqref{det}. The identification of this sum with the $p$th power of the direct sum norm, the general mesh limits, \eqref{primes}, the uniqueness argument following it, the double-frequency example and Proposition~\ref{rate} on cell averages and the rate of convergence are outside Lean.

For Section~\ref{enclose}, Lean checks \eqref{generate} on a right neighborhood of zero, uniqueness of the coefficients after truncation, Lemma~\ref{tail}, Proposition~\ref{brackets} and the bounds and limits in \eqref{newton}--\eqref{ext}. The enumeration argument is given on paper. Arb verifies the individual enclosures. The matrix estimates in the middle column are floating-point calculations.

\topic{Use of AI tools}
The research, the programs and a draft of this paper were developed with the assistance of AI models. The main AI contributions to the proof came from GPT-6.3 Astra. The author is responsible for the content.

\par\medskip
\begingroup
\phantomsection
\pdfbookmark[1]{References}{refs}
\renewcommand{\refname}{References}

\endgroup
\end{document}